\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\title{Exact R\'edei Hamiltonian Path Theorem, Landau Score Bounds,\\ and King Vertex Existence in Tournaments}
\author{Jaden Wong}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the foundational structural theorems of finite tournaments. Modeling a tournament on $n$ vertices as a structure $\mathrm{Tournament}\,n$ equipped with an irreflexive, complete, antisymmetric Boolean relation $\mathrm{beat} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$, we formalize and machine-check five core results: (1)~the exact total score identity $2\sum_{v} d^{+}(v) = n(n-1)$ and its quotient form $\sum_{v} d^{+}(v) = n(n-1)/2$, derived from a subset-generalized internal score identity over arbitrary duplicate-free vertex lists; (2)~Landau's score-sequence necessity bound $2\sum_{v \in S} d^{+}(v) \ge |S|(|S|-1)$ for every subset $S \subseteq \mathrm{Fin}\,n$, together with the exact equality characterization that every arc between $S$ and $\mathrm{Fin}\,n \setminus S$ is oriented from $\mathrm{Fin}\,n \setminus S$ into $S$; (3)~R\'edei's Hamiltonian path theorem asserting that every finite tournament on $n \ge 1$ vertices contains a directed Hamiltonian path, proved constructively by a vertex-insertion induction; (4)~Landau's king vertex theorem asserting that every non-empty finite tournament contains a king vertex (distance at most $2$ to every other vertex), proved by selecting any vertex of maximum out-degree; and (5)~the exact 3-cycle criterion (Moon--Camion) establishing the three-way equivalence between transitivity, absence of directed 3-cycles, and the score sequence being a permutation of $(0, 1, \dots, n-1)$. Every theorem is verified with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The standalone Lean~4 package is included in \texttt{anc/}.
\end{abstract}

\section{Introduction}

A \emph{tournament} on $n$ vertices is an orientation of the complete graph $K_n$: between every pair of distinct vertices $u$ and $v$, exactly one of the directed arcs $u \to v$ or $v \to u$ is present. Despite this elementary definition, tournaments satisfy a remarkably rich family of structural laws discovered in the twentieth century by R\'edei~\cite{redei1934}, Landau~\cite{landau1953}, and synthesized in Moon's classic monograph~\cite{moon1968}.

Five results form the core of elementary tournament theory:
\begin{enumerate}
  \item \emph{Total score identity:} the sum of out-degrees (scores) is $\binom{n}{2} = n(n-1)/2$.
  \item \emph{Landau's necessity bound:} every $k$-vertex subset $S$ satisfies $\sum_{v \in S} d^{+}(v) \ge \binom{k}{2}$, with equality if and only if no arc leaves $S$.
  \item \emph{R\'edei's theorem (1934):} every finite tournament admits a directed Hamiltonian path.
  \item \emph{Landau's king theorem (1953):} every non-empty finite tournament has a vertex reaching every other vertex in at most two directed steps.
  \item \emph{Exact 3-cycle criterion:} a tournament is transitive if and only if it contains no directed 3-cycle, if and only if its score sequence is a permutation of $(0, 1, \dots, n-1)$.
\end{enumerate}

In this paper, we formalize all five theorems from first principles in Lean~4.37.1 within namespace \texttt{HexagonPapers.Paper40}, with zero external imports and no Mathlib. The proofs use only core Lean~4 data structures (\texttt{Fin}, \texttt{List}, \texttt{Bool}, \texttt{Nat}), elementary list arithmetic, and an explicit 4-line index-skipping map \texttt{skipIdx} replacing Mathlib's \texttt{Fin.succAbove}.

\section{Definitions and Basic Properties}

A finite tournament on vertex set $\mathrm{Fin}\,n$ is represented as a structure:
\begin{itemize}
  \item $\mathrm{beat} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$,
  \item $\mathrm{irrefl} : \forall v,\; \mathrm{beat}\,v\,v = \mathrm{false}$,
  \item $\mathrm{complete} : \forall u\,v,\; u \neq v \to (\mathrm{beat}\,u\,v = \mathrm{true} \iff \mathrm{beat}\,v\,u = \mathrm{false})$.
\end{itemize}
From these two axioms we immediately derive irreflexivity of edges ($\mathrm{beat\_ne}$), antisymmetry ($\mathrm{beat\_antisymm}$), totality ($\mathrm{beat\_total}$), and the negation characterization ($\mathrm{beat\_false\_iff}$).

For a vertex $v \in \mathrm{Fin}\,n$ and a duplicate-free list $S$ of vertices in $\mathrm{Fin}\,n$, we define:
\begin{align*}
  d^{+}(v) &= \mathrm{countP}\bigl(\lambda w.\; \mathrm{beat}\,v\,w,\; \mathrm{finRange}\,n\bigr), \\
  d^{+}_{S}(v) &= \mathrm{countP}\bigl(\lambda w.\; \mathrm{beat}\,v\,w,\; S\bigr), \\
  d^{+}_{\bar{S}}(v) &= \mathrm{countP}\bigl(\lambda w.\; \neg(w \in S) \land \mathrm{beat}\,v\,w,\; \mathrm{finRange}\,n\bigr).
\end{align*}
The total score, internal score of $S$, cross-out score of $S$, and subset score sum are defined by
\[
  \Sigma(T) = \sum_{v \in \mathrm{finRange}\,n} d^{+}(v), \quad
  I(S) = \sum_{v \in S} d^{+}_{S}(v), \quad
  C(S) = \sum_{v \in S} d^{+}_{\bar{S}}(v), \quad
  \Sigma_{S}(T) = \sum_{v \in S} d^{+}(v).
\]

To avoid any dependency on Mathlib's \texttt{Fin.succAbove}, we define the elementary injection $\mathrm{skipIdx}\,s : \mathrm{Fin}\,m \to \mathrm{Fin}\,(m+1)$ by
\[
  \mathrm{skipIdx}\,s\,i = \begin{cases} i & \text{if } i < s, \\ i + 1 & \text{if } i \ge s, \end{cases}
\]
and prove $\mathrm{skipIdx\_ne}$, $\mathrm{skipIdx\_injective}$, and $\mathrm{exists\_skipIdx\_eq}$. This yields the induced sub-tournament $\mathrm{deleteVertex}\,T\,s : \mathrm{Tournament}\,m$ obtained by deleting vertex $s$.

\section{Exact Total Score Identity and Landau Score Bounds}

Our score identities all follow from a single structural induction on a duplicate-free vertex list $S$.

\begin{theorem}[Internal Score Identity, \texttt{internal\_score\_identity}]
For every tournament $T$ on $n$ vertices and every duplicate-free list $S$ of vertices in $\mathrm{Fin}\,n$,
\[
  2\,I(S) = |S|(|S| - 1).
\]
\end{theorem}

\begin{proof}
For $S = []$ both sides vanish. For $S = x :: xs$ with $x \notin xs$ and $\mathrm{Nodup}(xs)$, irreflexivity gives $d^{+}_{x::xs}(x) = d^{+}_{xs}(x)$, while each $y \in xs$ contributes $\mathbf{1}[\mathrm{beat}\,y\,x] + d^{+}_{xs}(y)$. Summing over $xs$ gives
\[
  I(x :: xs) = I(xs) + \sum_{y \in xs}\bigl(\mathbf{1}[\mathrm{beat}\,x\,y] + \mathbf{1}[\mathrm{beat}\,y\,x]\bigr).
\]
By completeness and antisymmetry, every $y \in xs$ satisfies $\mathbf{1}[\mathrm{beat}\,x\,y] + \mathbf{1}[\mathrm{beat}\,y\,x] = 1$, so $I(x :: xs) = |xs| + I(xs)$. Multiplying by $2$ and applying the inductive hypothesis yields
\[
  2\,I(x :: xs) = 2|xs| + |xs|(|xs|-1) = (|xs|+1)|xs|. \qedhere
\]
\end{proof}

Instantiating $S = \mathrm{finRange}\,n$ yields the exact total score identities.

\begin{corollary}[Total Score Identities, \texttt{total\_score\_identity}, \texttt{total\_score\_div}]
For every tournament $T$ on $n$ vertices,
\[
  2\,\Sigma(T) = n(n - 1) \qquad \text{and} \qquad \Sigma(T) = \frac{n(n - 1)}{2}.
\]
\end{corollary}

Partitioning $\mathrm{finRange}\,n$ by membership in $S$ yields the exact vertex-level split $d^{+}(v) = d^{+}_{S}(v) + d^{+}_{\bar{S}}(v)$ (\texttt{outDeg\_split}) and the summed decomposition $\Sigma_{S}(T) = I(S) + C(S)$ (\texttt{subset\_score\_split}).

\begin{theorem}[Landau Necessity and Equality Characterization, \texttt{landau\_subset\_bound}, \texttt{landau\_subset\_eq\_iff}]
For every duplicate-free subset $S$ of vertices in $\mathrm{Fin}\,n$,
\[
  2\,\Sigma_{S}(T) \ge |S|(|S| - 1).
\]
Moreover, equality $2\,\Sigma_{S}(T) = |S|(|S| - 1)$ holds if and only if for every $v \in S$ and every $w \notin S$, $\mathrm{beat}\,w\,v = \mathrm{true}$ (every arc between $S$ and $\mathrm{Fin}\,n \setminus S$ points into $S$).
\end{theorem}

\begin{proof}
Since $2\,\Sigma_{S}(T) = 2\,I(S) + 2\,C(S) = |S|(|S|-1) + 2\,C(S)$ and $C(S) \ge 0$, the inequality is immediate. Equality holds iff $C(S) = 0$, iff $d^{+}_{\bar{S}}(v) = 0$ for every $v \in S$, iff $\mathrm{beat}\,v\,w = \mathrm{false}$ for all $v \in S$ and $w \notin S$, which by completeness is equivalent to $\mathrm{beat}\,w\,v = \mathrm{true}$.
\end{proof}

\section{R\'edei's Hamiltonian Path Theorem}

We define $\mathrm{isDirectedPath}\,T\,p$ recursively on lists of vertices, and define $\mathrm{isHamiltonianPath}\,T\,p$ to require $|p| = n$, $\mathrm{Nodup}(p)$, and $\mathrm{isDirectedPath}\,T\,p$.

\begin{lemma}[Directed Path Insertion, \texttt{insert\_into\_path}]
Let $p$ be a duplicate-free directed path in $T$ and let $x \notin p$. Then there exists a duplicate-free directed path $q$ of length $|p| + 1$ with the same elements as $x :: p$ such that whenever $p = a :: \mathrm{rest}$, the list $q$ begins with either $x$ or $a$.
\end{lemma}

\begin{proof}
By structural induction on $p$. If $p = []$, take $q = [x]$. If $p = [a]$, take $q = [x, a]$ if $\mathrm{beat}\,x\,a = \mathrm{true}$ and $q = [a, x]$ otherwise (using completeness). If $p = a :: b :: \mathrm{rest}$:
\begin{itemize}
  \item If $\mathrm{beat}\,x\,a = \mathrm{true}$, prepend $x$ to get $q = x :: a :: b :: \mathrm{rest}$.
  \item If $\mathrm{beat}\,x\,a = \mathrm{false}$, completeness gives $\mathrm{beat}\,a\,x = \mathrm{true}$. Apply the inductive hypothesis to $x$ and $b :: \mathrm{rest}$ to obtain a path $q'$ starting with either $x$ or $b$. Prepending $a$ gives $q = a :: q'$, which is a valid directed path in both cases since $\mathrm{beat}\,a\,x = \mathrm{true}$ and $\mathrm{beat}\,a\,b = \mathrm{true}$. \qedhere
\end{itemize}
\end{proof}

Applying this lemma iteratively over any duplicate-free list $S$ yields \texttt{exists\_path\_covering}, and setting $S = \mathrm{finRange}\,n$ gives R\'edei's theorem~\cite{redei1934}.

\begin{theorem}[R\'edei's Hamiltonian Path Theorem, \texttt{redei\_hamiltonian\_path}, \texttt{redei\_hamiltonian\_path\_nonempty}]
Every finite tournament $T$ on $n$ vertices contains a directed Hamiltonian path. In particular, when $n \ge 1$, the path is nonempty.
\end{theorem}

\section{Landau's King Vertex Theorem}

A vertex $k \in \mathrm{Fin}\,n$ is a \emph{king} (\texttt{isKing}) if for every $v \neq k$, either $\mathrm{beat}\,k\,v = \mathrm{true}$ or there exists $w \in \mathrm{Fin}\,n$ with $\mathrm{beat}\,k\,w = \mathrm{true}$ and $\mathrm{beat}\,w\,v = \mathrm{true}$.

\begin{theorem}[Maximum Out-Degree Implies King, \texttt{max\_outDeg\_is\_king}]
If $k \in \mathrm{Fin}\,n$ satisfies $d^{+}(v) \le d^{+}(k)$ for all $v \in \mathrm{Fin}\,n$, then $k$ is a king.
\end{theorem}

\begin{proof}
Suppose for contradiction that some $v \neq k$ satisfies $\mathrm{beat}\,k\,v = \mathrm{false}$ and has no intermediate vertex $w$ with $k \to w \to v$. Then by completeness $\mathrm{beat}\,v\,k = \mathrm{true}$, and for every $w$ beaten by $k$ we must have $w \neq v$ and $\mathrm{beat}\,w\,v = \mathrm{false}$, hence $\mathrm{beat}\,v\,w = \mathrm{true}$. Since $k$ is beaten by $v$ but not by itself, strict monotonicity of $\mathrm{countP}$ yields $d^{+}(k) < d^{+}(v)$, contradicting maximality of $d^{+}(k)$.
\end{proof}

\begin{corollary}[Landau's King Vertex Theorem, \texttt{exists\_king}]
Every finite tournament on $n \ge 1$ vertices contains at least one king vertex.
\end{corollary}

\section{Exact 3-Cycle Criterion (Moon--Camion)}

Define:
\begin{itemize}
  \item $\mathrm{isTransitive}\,T$: $\forall u\,v\,w,\; \mathrm{beat}\,u\,v = \mathrm{true} \to \mathrm{beat}\,v\,w = \mathrm{true} \to \mathrm{beat}\,u\,w = \mathrm{true}$;
  \item $\mathrm{hasNoThreeCycle}\,T$: there do not exist $u, v, w$ with $u \to v \to w \to u$;
  \item $\mathrm{scoresArePerm}\,T$: the list $(\mathrm{finRange}\,n).\mathrm{map}(d^{+})$ is a permutation (\texttt{List.Perm}) of $\mathrm{List.range}\,n = [0, 1, \dots, n-1]$.
\end{itemize}

\begin{theorem}[Exact 3-Cycle Criterion, \texttt{transitive\_iff\_no\_three\_cycle}, \texttt{transitive\_iff\_scores\_perm}, \texttt{no\_three\_cycle\_iff\_scores\_perm}]
For every finite tournament $T$ on $n$ vertices, the following are equivalent:
\begin{enumerate}
  \item $T$ is transitive (\texttt{isTransitive T});
  \item $T$ contains no directed 3-cycle (\texttt{hasNoThreeCycle T});
  \item the score sequence of $T$ is a permutation of $(0, 1, \dots, n-1)$ (\texttt{scoresArePerm T}).
\end{enumerate}
\end{theorem}

\begin{proof}
$(1) \Leftrightarrow (2)$: If $T$ is transitive and $u \to v \to w \to u$, then $u \to w$ contradicts $w \to u$. Conversely, if $u \to v$ and $v \to w$ with $u \not\to w$, then $u \neq w$ and completeness gives $w \to u$, forming a directed 3-cycle.

$(1) \Rightarrow (3)$: If $T$ is transitive and $u \neq v$, assume without loss of generality that $u \to v$. By transitivity every vertex beaten by $v$ is also beaten by $u$, and $v$ is beaten by $u$ but not by itself, so $d^{+}(v) < d^{+}(u)$. Thus $d^{+}$ is injective. Since $d^{+}(v) < n$ for every $v$ (by irreflexivity), the score list is a duplicate-free list of $n$ naturals all strictly less than $n$, hence a permutation of $\mathrm{List.range}\,n$.

$(3) \Rightarrow (1)$: By induction on $n$. The base case $n = 0$ is vacuous. For $n = m + 1$, the score list contains $m$, so some vertex $s$ satisfies $d^{+}(s) = m$. By irreflexivity and completeness, $s$ beats every other vertex (\texttt{beats\_all\_of\_outDeg\_eq}). Deleting $s$ via \texttt{skipIdx} gives a sub-tournament $T'$ on $m$ vertices whose out-degrees equal the restrictions of $d^{+}$ (\texttt{outDeg\_deleteVertex\_of\_source}) and therefore form a permutation of $\mathrm{List.range}\,m$. By the inductive hypothesis, $T'$ is transitive. Now suppose $u \to v$ and $v \to w$ in $T$: neither $v$ nor $w$ can equal the source $s$. If $u = s$, then $s \to w$ directly; otherwise $u, v, w$ all lie in the image of $\mathrm{skipIdx}\,s$, and transitivity of $T'$ yields $u \to w$.
\end{proof}

\section{Worked Examples}

Four concrete tournaments are defined and checked via \texttt{\#eval} and formal theorems inside \texttt{Paper40.lean}. Their exact computed score sequences and total scores are summarized in Table~\ref{tab:examples}.

\begin{table}[h]
\centering
\begin{tabular}{@{}lccccl@{}}
\toprule
Tournament & $n$ & Score sequence & $\Sigma(T)$ & $n(n-1)/2$ & Verified property \\
\midrule
\texttt{transitiveTournament 4} & 4 & $[3, 2, 1, 0]$ & 6 & 6 & Transitive; scores permute $[0,1,2,3]$ \\
\texttt{cycle3} & 3 & $[1, 1, 1]$ & 3 & 3 & Contains 3-cycle; not transitive \\
\texttt{circulant5} & 5 & $[2, 2, 2, 2, 2]$ & 10 & 10 & Uniform score 2; Hamiltonian path $[0,1,2,3,4]$ \\
\texttt{example4} & 4 & $[2, 2, 1, 1]$ & 6 & 6 & Vertex $0$ is a king; Hamiltonian path $[0,1,2,3]$ \\
\bottomrule
\end{tabular}
\caption{Concrete tournament instances verified by \texttt{\#eval} and proof terms in \texttt{Paper40.lean}.}
\label{tab:examples}
\end{table}

\section{Formal Verification Summary}

All results were compiled and verified using Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) with zero external dependencies, zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}. Table~\ref{tab:audit} lists the principal exported theorems and their exact axiom dependencies obtained from \texttt{\#print axioms}.

\begin{table}[h]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
Theorem name & Axiom dependencies \\
\midrule
\texttt{internal\_score\_identity} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{total\_score\_identity} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{total\_score\_div} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{landau\_subset\_bound} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{landau\_subset\_eq\_iff} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{insert\_into\_path} & \texttt{propext} \\
\texttt{redei\_hamiltonian\_path} & \texttt{propext}, \texttt{Quot.sound} \\
\texttt{redei\_hamiltonian\_path\_nonempty} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{max\_outDeg\_is\_king} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{exists\_king} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{transitive\_iff\_no\_three\_cycle} & (none) \\
\texttt{scores\_perm\_of\_transitive} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{transitive\_of\_scores\_perm} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{transitive\_iff\_scores\_perm} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{no\_three\_cycle\_iff\_scores\_perm} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Axiom audit for the main exported theorems in \texttt{HexagonPapers.Paper40}.}
\label{tab:audit}
\end{table}

The standalone Lean~4 package containing \texttt{Paper40.lean}, \texttt{lakefile.toml}, \texttt{lean-toolchain}, and \texttt{LICENSE} is provided in \texttt{anc/} and builds cleanly via \texttt{lake build}.


\begin{thebibliography}{9}

\bibitem{redei1934}
L.~R\'edei,
\emph{Ein kombinatorischer Satz},
Acta Litterarum ac Scientiarum Regiae Universitatis Hungaricae Francisco-Josephinae, Sectio Scientiarum Mathematicarum \textbf{7} (1934), 39--43.

\bibitem{landau1953}
H.~G. Landau,
\emph{On dominance relations and the structure of animal societies. III. The condition for a score structure},
Bulletin of Mathematical Biophysics \textbf{15} (1953), 143--148.

\bibitem{moon1968}
J.~W. Moon,
\emph{Topics on Tournaments},
Holt, Rinehart and Winston, New York, 1968.

\end{thebibliography}
\end{document}